\documentclass[11pt,a4paper]{article}
\usepackage[margin=25mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs}
\usepackage[colorlinks=true,linkcolor=blue,urlcolor=blue,citecolor=blue]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}{Proposition}
\title{Sharp-Level Work Extraction from a Finite Closed Inventory Requires Residual Battery Correlations}
\author{Lin Tao\\\small Independent Researcher, Shanghai, China\\\small \href{mailto:teller.lin@outlook.com}{teller.lin@outlook.com}\\\small ORCID: \href{https://orcid.org/0009-0004-1291-515X}{0009-0004-1291-515X}}
\date{26 December 2026 (Revision 1)}
\begin{document}
\maketitle
\begin{abstract}
Does approaching the optimal finite-inventory work guarantee leave a battery that is independent of the spent resource? We study a closed energy-conserving model with \(n\) copies of two qubits, initially independent with excitation probabilities \(1/2\) and \(1/4\), and a sharp nondegenerate ladder battery. For success probability at least \(0.9\), we determine the exact finite-copy optimum for population of a single prescribed battery level and its matching second-order asymptotics. The extensive rate is \(0.1076788786\) energy quanta per copy, strictly below the ideal-reservoir rate \(0.1309297536\). Exact product output eliminates every positive 90\%-successful sharp level. More importantly, for every allowed energy-conserving unitary attaining the specified near-optimal second-order target at probability at least \(0.9\), the limiting inferior of the half trace distance from the product of its actual marginals exceeds \(2.2\times10^{-5}\). This conservative nonzero bound allows arbitrary coherent unitaries and arbitrary failure energies. The proof uses exact shell-rank saturation, a joint success-weighted central limit theorem, and two characteristic-function constraints on the measured joint energy law. The result distinguishes bounded entropy per extraction from vanishing operational correlations; it is not a cyclic-engine or general work--decoupling tradeoff theorem.
\end{abstract}
\section{The closed resource and the work event}
Single-shot energy-shell optimization and residual weight--system
correlations are established in the thermodynamic literature \cite{gemmer}.
Finite-bath corrections \cite{richens} and second-order thermal-operation
rates \cite{chubb} motivate a stricter question: at optimal fixed-failure
work in an explicitly finite closed inventory, must the battery remain
correlated with the other systems in an operational metric, rather than
only through a formal exact-factorization obstruction?
The model below fixes all resources to isolate this question. It
does not assume that every physical battery or extraction mechanism
satisfies these constraints.

Set \(k_B=1\), choose energy unit \(\Delta>0\) and \(\beta\Delta=b=\log3\).
Let \(\tau_x=\operatorname{diag}(1-x,x)\).
One resource copy consists of distinguishable qubits \(A,C\) with
Hamiltonian \(\Delta(N_A+N_C)\), \(N=|1\rangle\langle1|\).
The initial state is \(\rho=\tau_p\otimes\tau_q\), \(p=1/2,q=1/4\),
and the reference Gibbs state is \(\gamma=\tau_q\otimes\tau_q\).
Use \(n\) independent copies, denoting all \(2n\) qubits by \(R\).
The \(C\) qubits constitute exactly \(n\) initially thermal, expendable
qubits, not a free replenishable bath. The battery \(W\) has
nondegenerate levels \(0,\Delta,\ldots,2n\Delta\), initially \(|0\rangle\).
Only one arbitrary unitary \(U\) with \([U,H_R+H_W]=0\) is allowed.
Hamiltonians are fixed; no ancillary system, catalyst, external entropy
sink, measurement, conditional control, or reset resource is available.
The resource may remain changed and correlated. We count
no device-engineering assumption about implementing \(U\).

For integer \(j\), success is the event \(W=j\Delta\), not the event
\(W\ge j\Delta\). Require probability at least \(s_*=0.9\). Failed
runs count in the full unconditional output state
\(\omega=U(\rho^{\otimes n}\otimes|0\rangle\langle0|)U^\dagger\).
We compare the actual battery and resource marginals using
\[
 \delta(\omega)=\tfrac12\|\omega-\omega_R\otimes\omega_W\|_1 .
\]
This is stronger than a small error relative to a desired pure
battery level or a small entropy \emph{per copy}; neither condition
by itself implies \(\delta=0\) or \(\delta\to0\).

\section{Sharp finite-inventory rate}
Measure energies temporarily in units of \(\Delta\). Let \(A_n\) and
\(L_n\) be independent binomial variables with parameters \((n,p)\),
\((n,q)\); \(K=A_n+L_n\). In the input total-energy shell \(K=k\)
the positive eigenvalues are
\[
 a_\ell=\frac{3^{n-\ell}}{8^n},\quad
 g(k,\ell)=\binom n\ell\binom n{k-\ell},\qquad
 \max(0,k-n)\le\ell\le\min(n,k).
\]
There are \(M(k)=\binom{2n}{k}\) such values counted with
multiplicity, ordered by increasing \(\ell\); the remaining
joint shell eigenvalues are zero. These are unconditional shell
eigenvalues. The target subspace \(W=j\) within shell \(k\) has rank
\(d(k,j)=\binom{2n}{k-j}\), with out-of-range binomials zero.
Write \(m_n(k,j)\) for the sum of the largest
\(\min(d(k,j),M(k))\) positive shell eigenvalues.

\begin{theorem}\label{thm:rate}
For \(j>0\) the exact maximum success probability is
\(P_n(j)=\sum_k m_n(k,j)\), with \(P_n(0)=1\).
Let
\[
 j_n^*=\max\{j: P_n(j)\ge0.9\}.
\]
Writing \(h(x)=-x\log x-(1-x)\log(1-x)\), let \(r\) be the unique
root in \((q,(p+q)/2)\) of \(2h(r)=h(p)+h(q)\), and define
\[
 w=p+q-2r,\quad c=\log((1-r)/r),\quad
 a=1-b/c,\qquad \sigma^2=\tfrac14+\tfrac{3}{16}a^2 .
\]
Then
\begin{equation}\label{eq:rate}
 j_n^*=nw+\sqrt n\,\sigma\Phi^{-1}(0.1)+O(\log n).
\end{equation}
Here \(\Phi\) is the standard Gaussian CDF. Numerically
\(w\simeq0.1076788786\), \(\sigma\simeq0.5394839424\).
\end{theorem}
\begin{proof}
Energy conservation makes \(U\) block diagonal on joint total-energy
shells. Ky Fan's projection variational principle bounds the success
mass \emph{in each shell} by \(m_n(k,j)\), including for coherent
unitaries. Attainment is a single direct sum of permutations:
swap the selected highest-probability vectors at \(W=0\)
with distinct initially empty \(W=j\) vectors in the same shell.
The two sets are disjoint for \(j>0\). Complete by identity on all
other vectors. This is a legal energy-conserving unitary, with only
battery levels \(0,j\) occupied afterwards. Ties may be broken in
a fixed deterministic order.

For asymptotics, give an input string its rank \(I_k\) in its
shell (in descending eigenvalue order). Then
\(P_n(j)=\Pr(I_K\le d(K,j))\).
Put \(X_n=(A_n-np)/\sqrt n,\ Y_n=(L_n-nq)/\sqrt n\).
Hoeffding's inequality gives an event of probability \(1-O(n^{-2})\)
with \(|X_n|,|Y_n|\le\sqrt{C\log n}\), for a sufficiently large fixed
\(C\). On that event the multiplicities increase up to \(\ell\)
in the range of lower \(\ell\)'s: the ratio
\[
 \frac{g(k,t+1)}{g(k,t)}
 =\frac{(n-t)(k-t)}{(t+1)(n-k+t+1)}
\]
is at least one before the middle, and \(\ell<k/2\) by a fixed
fraction of \(n\). Every rank of an input string with that \(\ell\)
lies between \(g(k,\ell-1)\) and \((n+1)g(k,\ell)\);
the ratio of the lower multiplicity to \(g(k,\ell)\) is uniformly
bounded away from zero on the interior typical set.
Uniform logarithmic binomial entropy estimates therefore give
\[
 \log I_K=n[h(p)+h(q)]+\sqrt n\, bY_n+O(\log n).
\]
For \(j=nw+\sqrt n\,z\) with bounded \(z\), the exact rank has
\[
 \log d(K,j)=2nh(r)+\sqrt n\,c(X_n+Y_n-z)+O(\log n).
\]
The entropy relation has a unique interior solution, by strict
concavity and monotonicity of \(h\) below \(1/2\). Taylor
remainders above are \(O(\log n)\) on the same typical event.
The success event is sandwiched by
\(Z_n=X_n+aY_n\ge z\pm C'\log n/\sqrt n\).
The variance of that normalized sum of independent centered bounded
variables is \(\sigma^2>0\). Berry--Esseen gives locally uniformly
for bounded \(z\),
\(P_n(j)=1-\Phi(z/\sigma)+O(\log n/\sqrt n)\).
The density is positive at \(z_*=\sigma\Phi^{-1}(0.1)\),
so shifting \(j\) by sufficiently large multiples of \(\log n\)
on both sides brackets the threshold.
For global exclusion, \(d(K,j)\) is nonincreasing in \(j\ge0\)
on \(K\le n\); the discarded \(K>n\) probability is exponentially
small since \(\mathbb EK=3n/4\). The upper bracket excludes all
higher \(j\), not just those in the central-limit window. This proves
\eqref{eq:rate}, including integer rounding.
\end{proof}

\section{Ideal comparison and exact output product}
The reference ideal-reservoir benchmark permits arbitrarily sized
thermal ancillas, unlike the actual closed model. Its leading sharp
work in energy units \(\Delta\) is
\[
 w_{\rm id}=\frac{D(\rho\|\gamma)}{b}
 =p-q+\frac{h(q)-h(p)}{b}\simeq0.1309297536 ,
\]
with ideal second-order term \(\sqrt n\,\Phi^{-1}(0.1)/2\)
\cite{chubb}. In this diagonal example the converse also follows
directly by Gibbs preservation: if \(M\) is the success effect
on \(R\) given initial \(W=0\), then
\(\operatorname{Tr}(\gamma^{\otimes n}M)\le e^{-bj}\).
The hypothesis-testing entropy at success \(0.9\) bounds \(bj\);
the log likelihood is a sum of Bernoulli variables with variance
\(nb^2/4\). The corresponding diagonal thermal-operation direct
bound in the ideal closure follows from thermomajorization:
the Gibbs-scaled Lorenz curve of the input reaches one at total
Gibbs mass \(g_0\), the ground-level Gibbs weight of the battery.
Its height at \(g_j\) is the optimal test acceptance with mass
budget \(g_j/g_0=e^{-bj}\). If this height is at least \(s\),
the Lorenz curve dominates the target curve with vertices
\((0,0),(g_j,s),(g_j+g_0,1),(1,1)\), for extensive \(j\).
With \(s=0.9+o(1)\) slightly above threshold, any required
implementation error can be taken below that slack in the ideal
closure. The benchmark does not authorize such ancillary resources
in our model. The exact identity
\[
 b(w_{\rm id}-w)=2D(\tau_r\|\tau_q)>0
\]
uses the entropy equation for \(r\), not a claim that the final
resource is thermal at \(r\). Finite inventory thus leaves a
strict extensive gap already before imposing output independence.

\begin{proposition}\label{prop:exact}
If the exact final output is a product of its actual marginals
then either the battery remains at zero with certainty, or the
probability of every single battery level is at most \(3/4\).
Thus exact product output permits no positive 90\%-successful
sharp level for any \(n\).
\end{proposition}
\begin{proof}
Total energy is preserved as a distribution. Let \(Q(z)\) and \(B(z)\)
be the nonnegative-coefficient polynomials of the energy laws of
\(R,W\) respectively, each normalized at \(z=1\).
The product assumption implies
\[
 Q(z)B(z)=\left(\frac{1+z}{2}\right)^n
          \left(\frac{3+z}{4}\right)^n .
\]
Its constant term is nonzero. Unique factorization and \(B(1)=1\)
give \(B(z)=((1+z)/2)^u((3+z)/4)^d\) with
integers \(0\le u,d\le n\). If the exponents vanish the battery
is at zero. Otherwise its law is a convolution containing a
Bernoulli distribution with maximal atom at most \(3/4\);
convolution with any probability law cannot increase the largest atom.
Necessity is enough, without asserting that each factorization is
feasible. Identity evolution attains the zero-level guarantee.
\end{proof}

Exact polynomial factorization does not establish a uniform
approximate-product obstruction: tiny coefficient errors may alter
roots. We now derive operational stability specifically at the
second-order optimum.

\section{A robust obstruction at the near-optimal target}
\begin{theorem}\label{thm:robust}
Let \(j_n\) be feasible integers with
\[
 j_n=nw+\sqrt n\,\sigma\Phi^{-1}(0.1)+O(\log n),
\]
and let \(U_n\) be any allowed energy-conserving unitaries whose
actual success probabilities satisfy \(s_n\ge0.9\). Then
\[
 \liminf_{n\to\infty}\delta(\omega_n)>2.2\times10^{-5}.
\]
There is no restriction on the distribution of failure levels
or on shell coherences.
\end{theorem}
\begin{proof}
Let \(B_n(k)\) be the actual success mass at energy shell \(k\);
the shell inequality proved above gives
\(0\le B_n(k)\le m_n(k,j_n)\). Since \(P_n(j_n)\to s_*=0.9\),
\begin{equation}\label{eq:saturation}
 \sum_k|m_n(k,j_n)-B_n(k)|=P_n(j_n)-s_n\to0,\qquad s_n\to0.9 .
\end{equation}
This is a stronger property than attaining the total success rate.
There cannot be signed deficits that cancel across shells.

Put \(T_n=X_n+Y_n\) and \(Z_n=X_n+aY_n\).
The event of optimal shell selection \(E_n=\{I_K\le d(K,j_n)\}\)
differs from \(\{Z_n\ge z_*\}\) with probability \(o(1)\), by
the same typical-set inclusions and continuity of the limiting
normal law. The bivariate CLT gives \((T_n,Z_n)\) converging
to \((T,Z)=(X+Y,X+aY)\), where
\(X\sim N(0,1/4)\), \(Y\sim N(0,3/16)\) are independent.
Thus for every fixed real \(t\) the unnormalized
success-weighted characteristic sum tends to
\[
 A(t)=\mathbb E[e^{itT}\mathbf1_{\{Z\ge z_*\}}],\quad
 v=\operatorname{Var}T=7/16,\quad
 d=\operatorname{Cov}(T,Z)=1/4+3a/16.
\]
The integrand is bounded, with discontinuity on a null plane
of the joint normal. Equation \eqref{eq:saturation} transfers
this limit uniformly over feasible \(U_n\) at the given targets:
\[
 J_n(t):=\sum_k e^{it(k-3n/4)/\sqrt n} B_n(k)\longrightarrow A(t).
\]
No conditional moment of a failure law is needed.

Measure the two commuting local energies on the actual joint output,
with indices \(r_E,w_E\), and set
\[
 D_n=(r_E+j_n-3n/4)/\sqrt n,\qquad B_n'=(w_E-j_n)/\sqrt n .
\]
Their sum has precisely the original conserved \(T_n\) law,
even for coherent evolution, and \(B_n'=0\) with probability
\(s_n\). Let \(f_n(t),g_n(t)\) be their actual marginal characteristic
functions; \(C_n(t)=\mathbb E e^{itT_n}\).
For the actual joint law versus the product of its actual marginals,
take the two norm-one tests
\(e^{itD_n}\mathbf1_{\{B_n'=0\}}\) and \(e^{it(D_n+B_n')}\).
Trace duality (or measurement contractivity) implies
\[
 |J_n-s_nf_n|\le2\delta_n,\qquad
 |C_n-f_ng_n|\le2\delta_n.
\]
The battery atom gives \(|g_n|\ge 2s_n-1\) by the triangle inequality
regardless of all other phases, even for unrestricted failure energies.
Consequently the exact finite-\(n\) bound is
\[
 \delta_n\ge
 \frac{(2s_n-1)|J_n(t)|/s_n-|C_n(t)|}
 {2+2(2s_n-1)/s_n}.
\]
Taking limits at any fixed \(t\) gives
\begin{equation}\label{eq:freq}
 \liminf\delta_n\ge
 \frac{(8/9)|A(t)|-e^{-vt^2/2}}{34/9}.
\end{equation}
No convergence of individual marginal laws is assumed.

Let \(H=-\Phi^{-1}(0.1)>0\), \(\kappa=d/\sigma\).
Gaussian regression gives \(T=\kappa V+G\) with \(V=Z/\sigma\)
standard normal and independent Gaussian \(G\).
Completing the square and using the entire extension of
the Gaussian CDF yields
\(A(t)=e^{-vt^2/2}\Phi(H+i\kappa t)\);
the complex exponential integral extends analytically by Gaussian
domination on compact sets. For \(y\ge0\) its real part is
\[
 \operatorname{Re}\Phi(H+iy)
 =0.9+\phi(H)\int_0^y e^{u^2/2}\sin(Hu)\,du ,
\]
where \(\phi\) is the standard normal density.
Take \(t=5\). The independently rational-certified elementary
brackets below imply \(1.5<y=5\kappa<1.51\),
\(1.28<H<1.29\), \(\phi(H)>0.17\), \(e^{-25v/2}>0.0042\).
The integrand is nonnegative up to \(y\), since \(Hy<\pi\).
On \([0,1.5]\), use the nonnegative lower factors
\(e^{u^2/2}\ge1+u^2/2\) and
\(\sin(Hu)\ge Hu-(Hu)^3/6\).
Thus the integral exceeds or equals
\[
 I_0=1.28(1.5^2/2+1.5^4/8)
       -1.29^3(1.5^4/24+1.5^6/72)
       =\frac{746275779}{512000000}.
\]
It follows that \(|\Phi(H+iy)|>0.9+0.17I_0>9/8\).
In \eqref{eq:freq} the factor after extracting \(e^{-25v/2}\)
is positive. Substituting its certified lower value gives
\[
 \liminf\delta_n>
 0.0042\,\frac{(8/9)(0.9+0.17I_0)-1}{34/9}
 =\frac{24500453103}{1088000000000000}
 >2.2\times10^{-5}.
\]
The proof tests only commuting joint energies, hence it is a valid
lower bound for the full quantum half trace norm.
\end{proof}

\paragraph{Elementary certification.}
For completeness, the brackets used in the preceding argument
can be reproduced solely with rational arithmetic. For positive \(x\)
use \(u=(x-1)/(x+1)\), approximate \(\log x\) by
\(2\sum_{i=0}^{99}u^{2i+1}/(2i+1)\) with absolute remainder
\(2|u|^{201}/[201(1-u^2)]\). The two entropy-root evaluations at
\(r=0.32116,0.32117\) have opposite signs (respectively in
\((-8.40,-8.38)10^{-7}\) and \((1.4128,1.4131)10^{-5}\)).
Monotonicity brackets \(r\), then interval evaluation of \(a\)
gives \((-0.4680,-0.4678)\); squared endpoint comparisons using
\(d,\sigma^2\) give \(0.300<\kappa<0.302\).
Machin's identity and the alternating arctangent series to degree
25 give \(3.14159<\pi<3.14160\), implying
\(0.39894<1/\sqrt{2\pi}<0.39895\).
Integrate the alternating Taylor series of \(e^{-x^2/2}\) through
order 12 on \([0,1.28]\), \([0,1.29]\), bounding the remainder
by the first omitted term. This brackets \(\Phi\) at the endpoints
in \((0.89972,0.89974)\), \((0.90146,0.90149)\).
A lower alternating sum through order 11 at \(1.29\) gives
\(\phi(1.29)>0.173\).
The positive exponential Taylor sum at \(175/32=25v/2\) through
order 50 with tail at most
\((175/32)^{51}/(51![1-(175/32)/52])\) proves
\(e^{-25v/2}>0.0042\).
The included checker replays every comparison. No floating-point
substitution is needed for strict positivity.

\section{Resource accounting and scope}
For the binary attaining permutation in Theorem~\ref{thm:rate},
the unconditional battery law is
\((1-s)|0\rangle\langle0|+s|j\rangle\langle j|\)
with \(s\ge0.9\). Its energy gain in expectation is \(sj\Delta\);
its nonequilibrium free-energy gain is \(sj\Delta-\beta^{-1}h(s)\).
This is not a deterministic grant of \(j\Delta\) on every run.
The output is diagonal and the mutual information is at most
\(h(s)\le h(0.1)\), so both entropy and correlation costs in
free-energy units are bounded for this construction. Entropy
and energy conservation for the closed unitary give the exact ledger
\[
 n\beta^{-1}D(\rho\|\gamma)
 =\Delta F_\beta(W)+\beta^{-1}I(R:W)
  +\beta^{-1}D(\omega_R\|\gamma^{\otimes n}).
\]
The residual resource term is not extracted work. The thermal
reference is mathematical, not an ancillary supply. Restoring \(R\)
to its initial state while independently charging \(W\) without
additional resources is impossible even by mean-energy conservation.
No consumed \(C\) reset is performed. A later load or measurement
requires accounting for its own resources, and the bounded
binary-entropy ledger does not implement a reset. The bounded
mutual information of the binary construction does not contradict
Theorem~\ref{thm:robust}, which is about vanishing actual product
distance and includes all competitors, not about an extensive
entropy penalty. Results on ergotropy and correlations for other
quantum battery architectures \cite{andolina} do not assert
this particular product distance under fixed 90\% sharp-level
success in the closed ladder.

Our conclusions concern fixed single-level success, exact energy
conservation and the stipulated finite inventory. The lower constant
is deliberately conservative; no sharp optimal trace-distance
constant or full work--independence tradeoff is claimed. Lower
targets, growing baths, approximate energy conservation, additional
ancillas, repeat/cyclic extraction and threshold-energy events
require separate analysis. The shell optimization is a standard
principle, and post-extraction correlations are known in substance.
The new quantitative question addressed here is their unavoidable
nonvanishing operational distance at the exact second-order frontier
in this closed model.

\section*{AI disclosure}
This work was developed under the author's direction with extensive assistance from generative AI in mathematical research and manuscript preparation. The AI assistant contributed to the mathematical arguments and drafted most of the manuscript.

\end{document}